\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\osc}{osc}
\newcommand{\bmD}{d_{\rm BM}}
\newcommand{\RR}{\mathbb R}
\newcommand{\papertitle}{A stability crossover for the centering gap of symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{21 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(h\) be the Banach--Mazur distance excess of a symmetric decagon from the affine-regular hexagon, and let \(e\) be the allowed loss in its centering gap from the maximum at that distance. How far can the decagon move from the maximizer? We obtain a sharp joint asymptotic as \(h\) and \(e\) tend to zero, conditional on the stated vertex-index premises. A change of radius gives displacement of order \(h\sqrt e\). Opening a contact at a split vertex gives displacement of order \(e/h^2\) even after optimal linear alignment. At \(e/h^6\to\tau\), the limiting profile changes from a square root to an affine function at \(\tau=0.4352702539\ldots\). A split release combined with a decrease in radius attains the affine branch.
\end{abstract}
\PaperAssuranceStatus{This is a provisional analytic result. The alignment calculation uses explicit polygons. The sharp comparison over all decagons also uses earlier provisional results on actual minimizing enclosures and extremal shapes. AI reviewers examined the proof note and the preceding manuscript revision. Finite calculations check specific parts of the argument. Qualified human mathematical examination and formal verification are undocumented. The joint argument and its predecessor results still need independent verification before the global theorem can be treated as established.}

\section{Two ways to leave the maximizing shape}
For a convex body \(K=-K\subset\RR^2\) with interior, an enclosing polygon costs the sum of the gauges \(\|x\|_K=\inf\{t>0:x\in tK\}\) of its extreme vertices. Write \(V(K)\) for the infimum over all enclosing polygons \cite{bl}, \(W(K)\) for the infimum over origin-centered enclosing parallelograms and \(G(K)=W(K)-V(K)\) for the centering gap. We use the untranslated linear distance
\[
 \bmD(K,L)=\inf\{d\ge1:L\subset AK\subset dL,\ A\in{\rm GL}(2,\RR)\}.
\]
Put \(H=\{(x,y):|x|,|y|,|y-x|\le1\}\). Let \(\mathcal D_h\) be the class of origin-symmetric planar convex polygons with exactly ten extreme vertices and \(\bmD(K,H)=1+h\). Under the hypotheses below the level maximum \(M_{10}(h)=\max_{\mathcal D_h}G\) has one maximizing linear-equivalence class \(K_h^*\) for all sufficiently small positive \(h\) \cite[Theorem~1.1]{finite}. Define
\[
 D(K)=M_{10}(h)-G(K),\qquad \rho(K)=\bmD(K,K_h^*)-1,\qquad
 \omega_h(e)=\sup_{K\in\mathcal D_h,\ D(K)\le e}\rho(K).
\]
The four-contact family of decagons fixes the split endpoint at its hexagon contact and imposes simultaneous cap, gauge and centered-orientation equalities \cite[\S2]{stability}. At fixed \(h\), changing the radius along this family gives the sharp square-root law \cite[Theorem~1.1]{stability}. Its remainder depends on \(h\). When the two parameters decrease together, a second deformation becomes competitive. Two adjacent vertices of the decagon approach the same hexagon corner. One endpoint of their short connecting side can move while the distance to \(H\) stays fixed. Deciding how much of this movement survives a new linear alignment \emph{between the two decagons} is the crux of the joint problem.

Write
\[
 r=\sqrt2,\quad v=1+1/r,\quad a=1-1/r,\quad \lambda=(12+r)/24,\quad
 b=v/\lambda=(132+60r)/71 .
\]
\begin{theorem}[Joint stability]\label{th:joint}
Assume the predecessor results specified below. Let \(h\downarrow0\) and \(e=e(h)>0\).
\begin{enumerate}
\item If \(e=o(h^6)\), then \(\omega_h(e)\sim (2^{1/4}+2^{-1/4})h\sqrt e\).
\item If \(e/h^6\to\tau\in(0,\infty)\), then \(\omega_h(e)/h^4\to\Phi(\tau)\), where
\begin{equation}\label{eq:profile}
 \Phi(\tau)=
 \begin{cases}
 v\sqrt{2\tau/r},&\tau\le\tau_*,\\
 b\tau+a^2/(2rb),&\tau\ge\tau_*,
 \end{cases}
 \qquad \tau_*=\frac{(v+2^{3/4})^2}{2rb^2}.
\end{equation}
\item If \(h^6=o(e)\) and \(e=o(h^4)\), then \(\omega_h(e)\sim b\,e/h^2\).
\end{enumerate}
Either sign of radius variation on the four-contact family attains the leading radial value. A split release with a radius decrease attains the affine value. At \(\tau_*\) both constructions attain the limit.
\end{theorem}

We first bound the cost of opening each contact and construct decagons with two specified slacks. We then minimize the simultaneous displacements of their side incidences over all alignment matrices. Only two transverse slacks survive at the required order. A finite linear program determines which of them pays for the greatest displacement and how much of the budget to spend on the radius.

\paragraph{Predecessor hypotheses.}
In the sequel S, F and Q denote \cite{stability}, \cite{finite} and \cite{quartic}, respectively, in their cited editions. The entry argument also uses the compactness of optimal sandwich maps from the cubic-extremizer paper \cite[\S6]{ce}, through S, Lemma~5.1, and F, \S6.2. Q, \S2, traces P1 and P2 to the earlier enclosure papers. These are the author's provisional preprints. H1 and complete H2 give the hexagon minimum \(3+2\sqrt2\), the cardinality and triangle bounds, and the full equality classification, including off-center enclosures. H1 differs from the hexagon value \(6\) asserted in \cite[abstract and Remark~2 following Theorem~4.1, arXiv v1]{bl}. P1 and P2 give quantitative shape extraction and the localized comparisons for every relevant actual enclosure on a common radial interval, including \(g\ge1-Lh\) for fixed finite \(L\) (Q, \S2; F, \S2.1). We use Q, Lemma~3.1 and Theorems~1.1 and~5.2, and the finite maximizer and entry theorems of F and S. Their use is explicit in Section~\ref{sec:lift}. The geometric computations in Sections~\ref{sec:release}--\ref{sec:align} apply to the displayed polygons independently of the index hypotheses.

\section{What the deficit controls}\label{sec:lift}
An \emph{actual lift} of a decagon chooses an optimal map to the hexagon sandwich, a minimizing radius in the localized diagonal orientation, and the loss when the centered optimum chooses the competing orientation. The twelve nonnegative slacks \(c=(c_1,\dots,c_{12})\) of F, (19)--(22), and the radius parameter \(t\) are analytic local coordinates. The first three slacks measure outer strip contacts and the next four measure inner supporting-side contacts. Rows 8--10 describe the endpoint, cap and gauge constraints on the diagonal branch. Rows 11--12 record the centered orientation comparison. At zero slack the radius varies along the four-contact family. Write \(t_*(h)\) for its maximizing parameter, \(u=t-t_*(h)\), \(C_s=\sum c_i\), and \(E=D(K)/h^4\).

\begin{lemma}\label{lem:loss}
Every sequence in \(\mathcal D_h\) with \(h\downarrow0\) and \(E\to0\) has actual local lifts on a full tail. In these coordinates
\begin{equation}\label{eq:loss}
 E=\frac r2u^2+\sum_{i=1}^{12}\lambda_i c_i+o(u^2+C_s).
\end{equation}
All prices are positive. In particular \(\lambda_7=\lambda\) and \(\lambda_{11}=(11-5r)/12\).
\end{lemma}
\begin{proof}
S, Lemma~5.1, gives \(h_0,\varepsilon_0>0\) such that each \(D\le\varepsilon_0h^4\), \(0<h<h_0\), admits an actual lift in a common neighborhood. The map compactness used here (F, \S6.2; \cite[\S6, opening paragraphs]{ce}) follows from common inner and outer radii: a subsequence of the optimal maps converges to a hexagon symmetry. After that symmetry is removed, normalizing a correction larger than order \(h^2\) gives a unit solution of the six homogeneous contact inequalities, whose only solution is zero. The entry proof uses the quartic equality classification even for sequences approaching the maximum from below. On this lift the normalized objective \(f(h,c,t)\) of F, (23), is the actual normalized gap. Put \(J(h,t)=f(h,0,t)\). Equations (9)--(10) of S, using F, Lemma~4.2, give on a fixed smaller box
\[
 \begin{aligned}
 E&=A+R_s,\quad A=J(h,t_*)-J(h,t),\quad R_s=J(h,t)-f(h,c,t),\\
 A&\ge k_tu^2/2,\qquad k_s C_s\le R_s\le K_s C_s ,
 \end{aligned}
\]
with positive constants independent of \(h\). Consequently \(C_s\le E/k_s\) and \(|u|\le\sqrt{2E/k_t}\) before taking any Taylor expansion. Thus \((h,c,t)\to(0,0,t_0)\), where \(t_0=t_*(0)\). At \(t_*(h)\) the radial derivative vanishes. Joint analyticity, \(J_{tt}(0,t_0)=-r\), and Taylor's formula give \(A=(r/2+o(1))u^2\). Integrating \(-\partial_{c_i}f(h,\theta c,t)\) from \(\theta=0\) to 1 with weights \(c_i\) gives \(R_s=\sum_i(\lambda_i+o(1))c_i\), uniformly, including when some or all slacks vanish. The prices are F, (33).
\end{proof}

\section{Opening the split contact at fixed distance}\label{sec:release}
Set \(T=1+r,\ G_0=2+r,\ s=2-r,\ \theta=r-1,\ B=T/2\).
We use F's frame \(M\) separately for each body. Denote the raw parameters called \(a,b\) in F by \(a_0,b_0\); the constants \(a,b\) in Theorem~\ref{th:joint} have a different role. With \(e_1,e_2\) the coordinate vectors, write
\[
\begin{gathered}
 \Gamma=G_0-a_0h,\quad \sigma=s+(b_0+s-\theta\beta)h,\quad
 U_y=1+\beta h-\beta h^2/\sigma,\quad d=\Gamma h U_y/(1+\Gamma\beta h),\\
 E_1=Me_1=(1+h,d),\qquad E_2=Me_2=(\beta h,U_y),\qquad V_s=E_1+\Gamma E_2 .
\end{gathered}
\]
The five vertices in the \(M\)-frame and their negatives in cyclic order are given by F, (5):
\begin{equation}\label{eq:vertices}
\begin{aligned}
 P_0&=E_1, &P_1&=(1-h^2/(1-d)+\eta h^2,\,1+h), &P_2&=E_2,\\
 P_3&=(-\sigma,1+h-\sigma)+\zeta h^2E_2, &P_4&=-E_1+ghV_s,&P_{i+5}&=-P_i .
\end{aligned}
\end{equation}
Here \(g\) is the amplitude of the split. The free physical radius is \(Z=T+z_1h+th^2\), \(z_1=13/12+5r/6\). For a general lift \(M\) specifies coordinates; the actual optimal sandwich map can have the additional factor \(R\) from F, (18).

Prescribe small \(c_7,c_{11}\ge0\) and \(t\) near \(t_*(h)\), setting the other ten slacks to zero. The inverse in F, Lemma~4.2, first gives a formal point. We verify its geometric and index meaning. The first six zero rows give \(R=I,\eta=\zeta=0\): these choices solve the six equations for all nearby remaining shape parameters, and the six-variable block of F, (30), is invertible. With \([p,q]=\det(p,q)\), F, (19), (25), yields the exact relation
\[
 c_7=-\frac{g-g_{\min}}h[V_s,e_1+P_3],
 \qquad g_{\min}=[1+(1+\Gamma\beta)h]^{-1}.
\]
Here \(-[V_s,e_1+P_3]\to1\). At \(g=g_{\min}\), \(P_4=-e_1\). Increasing \(g\) moves this endpoint along the short-side line. That line continues to contain the hexagon contact, while the adjacent long side releases it.

For completeness, the two inner side/hexagon-vertex tests released are \((3,3)\) and its antipode \((8,0)\) in the numbering of F, \S5.2. Their signs are the sign of \(c_7\). Six other inner and three outer equalities persist exactly. The 99 remaining leading signs in F, \S5.2 and Q, Appendix~A, are strict at constant or first order and depend only on the unchanged limiting raw parameters. In particular \(gh>0\) and \(g\to1\). The polygon has ten extreme vertices and \(H\subset MK\subset(1+h)H\). The proof of F, Theorem~5.1, uses only the six retained contacts for optimality. After removing a hexagon symmetry, subtract those exact finite contacts, cancel \(gh\) on the short side as in F, (20), and normalize by the competing map displacement. The limiting six inequalities in F, (42), have only the zero solution. Compactness therefore excludes a smaller factor and excludes any further optimal map, even if its displacement is arbitrarily small relative to \(h\). The maps are exactly \(S_0M\), \(S_0H=H\).

The index identification uses P2. In F, (8)--(12), the diagonal cost is minimized on one collar with
\(Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\}\), where \(C_h\) is the cap and \(Q_g\) the root of the gauge equation. Here \(c_8=c_9=c_{10}=0\) gives \(Q=1,\ Z-1=C_h,\ Q_g(Z)=1\). Since \(0<Q_g'<1\) on the collar, the active constraint is the endpoint just below the junction and the cap just above. The normalized one-sided cost slopes tend to \(-1/2\) and \(T-1/2\) as \((h,c,t)\to(0,0,t_0)\) (F, \S6.1; S, Lemma~2.1). Strict signs persist. Branch convexity on the fixed collar and radial localization make the junction the actual diagonal minimum \(V_d\). Let \(W_d\) be the diagonal centered cost and \(C\) the competing centered cost. The last two rows give \(C-W_d=h^2c_{11}\ge0\); hence \(W=W_d\). Here \(W_d-V_d=h^2/4+O(h^3)>0\) by the local expansions, so \(V=\min(V_d,C)=V_d\). Since \(g=1+O(h)\), P2 applies with a fixed finite \(L\). This realizes every prescribed pair of small nonnegative slacks above, including its boundary, with the actual deficit of Lemma~\ref{lem:loss}.

\section{The displacement after optimal alignment}\label{sec:align}
For side \(i\) let \(n_i\) be the outward covector taking value one at both endpoints. Number the incidences \(2i,2i+1\) at \(P_i,P_{i+1}\), \(0\le i\le4\). The other half-cycle follows by central symmetry. The limiting vertices and normals are respectively
\[
 (e_1,(1,1),e_2,(-s,\theta),-e_1),\qquad
 ((1,0),(0,1),(-1,1),(-1,1),(-1,1/G_0)).
\]
The final normal comes from the shrinking side and must be retained. At incidence \(j\) denote the limiting endpoint and normal by \(p_j^0,n_j^0\). For a vector of ten normal displacements \(z\), define
\[
 N(z)=\inf_{U\in\RR^{2\times2}}\osc_j(n_j^0 U p_j^0+z_j),
 \qquad \osc_j w_j=\max_j w_j-\min_j w_j .
\]
Let \(k=-(2+3r)/6\), \(c_0=\theta/T\). The relevant arrays are
\[
 \begin{aligned}
 b_t&=(0,0,0,k,0,-c_0/s,c_0/\theta,0,0,v),\\
 b_7&=(0,0,0,-r/3,0,0,0,T,0,0),\\
 b_{11}&=(0,0,0,-1/(3B),0,0,0,0,0,0).
 \end{aligned}
\]
\begin{proposition}[Joint alignment estimate]\label{prop:align}
For lifts tending to the maximizing profile as \(h\downarrow0\), put \(m=h^3|u|+h^2 C_s\). Then
\begin{equation}\label{eq:allmap}
 \rho=N(h^3u b_t+h^2c_7b_7+h^2c_{11}b_{11})+o(m).
\end{equation}
The error is absolute on this scale, including directions where the leading signal cancels. At the base the displacement is zero.
\end{proposition}

\paragraph{Derivatives in the inverse chart.}
Write \(g=1+h\gamma,\ \beta=\beta_*+h\mu,\ a_0=a_*+h\alpha,\ b_0=b_*+h\chi,\ \eta=h\epsilon,\ \zeta=h\xi\). The reference values \(a_*,b_*,\beta_*=r/3\) are F, (4). At \(h=0\), two rows of its affine system (30) read
\[
 c_7=\gamma+m_0,\qquad
 c_{11}=-3B(\mu+\Lambda_W+r\gamma/3),\qquad m_0=1+G_0\beta_*,
\]
with the constant \(\Lambda_W\) of F, (4). The entries below are \(\partial q/\partial x\) at \(h=0\), with row variable \(q\) and column coordinate \(x\). These two controls determine the leading transverse normal displacement:
\[
\begin{array}{c|rrrr}
q\backslash x &c_7&c_{11}&c_i\ (i\ne7,11)&t\\ \hline
 \gamma&1&0&0&0\\
 \mu&-r/3&-1/(3B)&0&0 .
\end{array}
\]
In particular, on the entire limiting zero-slack interval \(\gamma=-m_0\) and \(\mu=-\Lambda_W+rm_0/3\). The radius \(t\) enters only rows 9 and 10 via \(t-L_2(\mu)\). Their coefficients of \(\alpha,\chi\) are \(1/T^2,T\) respectively, so varying \(t\) is absorbed by \(\alpha_t=T^2,\ \chi_t=\theta/T\). This proves constancy on an interval, as needed for a joint remainder.

First move along the zero-slack line to the new \(t\). Joint analyticity of the inverse on a fixed box gives \(\beta_t=O(h^2),\ d_t=O(h^3),\ \sigma_t=O(h^2)\) uniformly. At \(P_3\) the velocity is \(-\sigma_t(1,1)\) and the adjacent normals have component sums \(O(h)\). Also \(P_4=-e_1\) identically. On substituting in \eqref{eq:vertices}, all incident projected \(t\)-derivatives are divisible by \(h^3\) in the analytic chart. Their normalized values at the base are \(b_t\), as computed in S, Table~1. Continuity gives the integrated signal \(h^3u(b_t+o(1))\), for either sign and arbitrarily small \(u\).

Next vary the slacks at that same radius. The table and continuity give
\[
 \Delta\gamma=c_7+o(C_s),\qquad
 \Delta\mu=-rc_7/3-c_{11}/(3B)+o(C_s).
\]
Here is the order count for the other controls. The \(\alpha\) variation enters \(\Gamma\) at order \(h^2 C_s\) and \(d\) at order \(h^3 C_s\); it enters \(P_4\) through \(gh\,\Delta V_s=O(h^3C_s)\). Changes of \(\chi\) and \(\mu\) in \(\sigma\) move \(P_3\) along \((1,1)\) at order \(h^2 C_s\), which the limiting normals annihilate. The variables \(\epsilon,\xi\) first enter the vertices at \(h^3 C_s\). Relative hexagon-map entries do not enter \eqref{eq:vertices} in this frame. The auxiliary scalar radius and loss variables affect the body only through its shape controls. Thus \(P_0,P_1\) have no order-\(h^2C_s\) signal. At \(P_2\) the motion \(h^2\Delta\mu(1,1)\) projects to \(\Delta\mu\) at incidence 3 after division by \(h^2\), and to zero at incidence 4. At \(P_4\) the motion \(h^2c_7(1,G_0)\) projects to \(Tc_7\) at incidence 7 and zero at incidence 8. The antipodal endpoint \(P_5\) contributes no leading transverse signal. This gives precisely \(c_7b_7+c_{11}b_{11}\) and proves the vanishing of each of the ten other slack columns at this order.

\paragraph{Proof of Proposition~\ref{prop:align}.}
It remains to pass from incidence velocities to the infimum over all relative maps.

\paragraph{Finite polygon norms and uniform errors.} Put \(m=h^3|u|+h^2 C_s\). Raw vertex movements are \(O(h^2(|u|+C_s))\). The changes of all normalized side normals are also of this order. On the four long sides this follows from their denominators being bounded away from zero. On the short side use the equations \(n_4 E_1=-1,\ n_4 V_s=0\), whose determinant tends to \(G_0\); the factor \(gh\) cancels exactly. Replacing a moving normal by its base normal in a velocity integral, or reversing a finite chord, therefore introduces at most \(O(h^4(|u|+C_s)^2)=o(m)\). The reverse displacement follows from the exact endpoint identity \(n_i'P'_j=1\).

Nonincident tests do not overtake the incident tests here. At the base, aside from antipodes and incidences, the only further limiting equalities are side 0 at \(-P_4\), side 2 at \(P_4,-P_0\), and side 3 at \(P_2,-P_0\). Their margins divided by \(h\) tend respectively to \(1,1/s,G_0-1+1/s,1/\theta,G_0-1\). These follow by substituting the finite normals of S, \S4, namely \(n_0=(1,h/(1-d))/(1+h/(1-d)), n_2=(-1+h/\sigma,1), n_3=(-1,(1-\sigma)/(1+h-\sigma))\) at the maximizing body. Every other nonincident test has a positive limiting margin. The moving short-side normal is regular as just shown. Since the raw perturbations and the alignment perturbations of order \(m\) are \(o(h)\), the same separation works in both inclusions.

\paragraph{Why distant alignments cannot improve the answer.} The identity frame gives a sandwich factor \(1+O(m)\) by the preceding normal estimates. Choose an optimal alignment and normalize its scalar to the inner and outer sandwich. Both polygons lie between \((1-Ch)H\) and \((1+Ch)H\), so compactness gives a subsequence on which the map tends to a symmetry \(S_0\) of \(H\). In fact it is \(S_0(I+O(h))\): compare \(H\) to its image in both directions after factoring out \(S_0\). At each incidence of \(H\), the outer and inverse inequalities for a perturbation \(U\) give \(|nUp|\le C(h+\|U\|^2)\). The incidence functionals span the matrix dual, yielding \(\|U\|=O(h)\).

The first-order outward height on each open side of \(H\) is the piecewise-linear interpolation of the first-order normal heights of its limiting vertices. More explicitly, intersect the polygon boundary with a transversal at a fixed affine side-coordinate in the relative interior, away from the break, and interpolate along that edge. The endpoint abscissae move by \(O(h)\), while the endpoint normal heights differ by \(O(h)\). Thus after division by \(h\) the limiting interpolation uses the original abscissae. The only pair of sides with an interior break is \([e_2,-e_1]\) and its antipode. In the coordinate from \(e_2\) to \(-e_1\), the heights there are \(0,1,0\) at \(0,s,1\): in the base frame the contacts at \(e_2\) and \(-e_1\) have height zero, and the outer strip at \(P_3\) has height \(h\). A perturbation \(I+hB\) with \(B\) convergent adds the affine height \(nBp\); the \(O(h)\) tangential reparametrization does not change the limiting break. Since the aligned boundaries differ by \(O(m)=o(h)\), the broken sides and the position of the break must correspond. A hexagon symmetry preserving the side after a possible sign either fixes both endpoints or interchanges them. The latter would place the break at \(1-s\ne s\). The former fixes two independent vectors. Hence \(S_0=\pm I\). This excludes rotations and reflections not removed by central symmetry, even as the bodies degenerate.

After removing the sign, the optimal map is \(I+U\) with \(U\to0\). The identity-frame comparison already bounds both norms between the two bodies by \(1+O(m)\). Composing gives the same bound between the base body and its image by \(I+U\) in both directions. At its incidences \(|n_iUP_j|\le C(m+\|U\|^2)\); the first four rows have a full-rank limit (they evaluate both coordinates of the two rows of a matrix). Hence \(U=O(m)\) uniformly. This argument bounds all optimizers without a prescribed relation between \(u\), the slacks and \(h\).

For \(U=O(m)\) the forward and inverse operator norms have linear terms \(\max_j(n_iUP_j+z_j)\) and \(-\min_j(n_iUP_j+z_j)\), with uniform \(o(m)\) errors. Here \(z\) is the array in \eqref{eq:allmap}. Their product gives the oscillation. Replacing the base matrix rows with their limits costs \(o(m)\). Conversely the limiting program has a minimizer of size \(O(m)\) after taking out a scalar, since the homogeneous oscillation is coercive modulo the identity. Use its matrix as a trial perturbation. The lower and upper estimates prove \eqref{eq:allmap}.

\paragraph{The pure split.}
Let \(u=c_{11}=0\) and let \(c_7>0\) be the only open slack. In the limiting program for \(b_7\) the matrix
\[
 \begin{pmatrix}1/2&-1/2\\1/2+1/r&1/2\end{pmatrix}
\]
puts the ten signals in \([0,v]\). For a matching lower bound, use weights \(-a,a,-1/r,1/r\) on incidences 1, 2, 6 and 7, respectively. The positive and negative masses are both one. The four matrix moments vanish, and the weighted sum of \(b_7\) is \(v\). Every alignment therefore has width at least \(v\). Its weighted radial signal is \(-a\). This sign will select a radius decrease in the mixed family. In particular
\[
 D=(\lambda+o(1))h^4 c_7,\qquad \rho=(v+o(1))h^2 c_7 .
\]
At fixed sufficiently small positive \(h\) the first-order quantities are the finite price \(\lambda_7(h)=-\partial_{c_7} f(h,0,t_*(h))\) and width \(v_7(h)\) obtained with the finite base incidence rows and the signals \(h^{-2}n_i\partial_{c_7}P_j\). The fixed-polygon forward and inverse norm expansion of S, \S3, gives \(\rho=h^2v_7(h)c_7+O_h(c_7^2)\); analyticity gives \(D=h^4(\lambda_7(h)c_7+O_h(c_7^2))\). The finite width and price tend to \(v,\lambda\) by the preceding derivative and row limits. Their ratio explains the scale \(e/h^2\).

\section{The limiting budget and its sharp envelope}\label{sec:profile}
Suppose first that \(e/h^6\to\tau\in(0,\infty)\). Put \(x=u/h,\ y=c_7/h^2,\ z=c_{11}/h^2\). The uniform bounds of Lemma~\ref{lem:loss} give compactness for these rescaled variables on every sequence with \(D\le e\). Dropping the ten remaining nonnegative prices in \eqref{eq:loss} and applying Proposition~\ref{prop:align} gives an upper bound on the limiting supremum:
\begin{equation}\label{eq:critical}
 \max\big\{N(xb_t+yb_7+zb_{11}):
       rx^2/2+\lambda y+\lambda_{11}z\le\tau,\quad y,z\ge0\big\}.
\end{equation}
Conversely, prescribe \(t=t_*(h)+hx,\ c_7=h^2y,\ c_{11}=h^2z\) on the released family. For every triple with a strict budget margin, Section~\ref{sec:release} gives actual decagons and \eqref{eq:loss} gives \(D<e(h)\) eventually. For a boundary triple multiply \(x\) by \(\sqrt{1-\varepsilon}\) and \(y,z\) by \(1-\varepsilon\), pass to the limit, then send \(\varepsilon\) to zero. Thus \eqref{eq:critical} is the limit of \(\omega_h(e)/h^4\).

\paragraph{Eliminating the alignment matrix.}
Let \(A_j\) be the row of four coefficients of \(U\mapsto n_j^0Up_j^0\). The dual unit ball for \(N\) is
\[
 \left\{w:\sum_j w_j A_j=0,\ \sum_j|w_j|\le2\right\}.
\]
Indeed, the identity matrix translates every signal by the same amount. The dual of the oscillation is the difference of positive and negative measures of equal mass at most one; annihilating the matrix rows takes the quotient. Each nonzero extreme point is a minimal linear dependence of the rows, normalized to positive mass one. If the kernel on its support had dimension at least two, a nonzero perturbation could preserve the signed total absolute mass and all signs in both directions. Conversely a dependence of minimal support spans a line on that support and its normalized endpoints are extreme. The row rank is four, so a minimal dependence uses at most five rows.

For each signed extreme point set
\[
 A=|w\cdot b_t|,\qquad B'=\max\{0,w\cdot b_7/\lambda,
                                      w\cdot b_{11}/\lambda_{11}\}.
\]
The sign of \(x\) is free. At fixed \(X=|x|\) the remaining linear budget goes to the largest positive normalized slack signal. The value for this \(w\) is the maximum of \(AX+B'(\tau-rX^2/2)\) on \(0\le X\le\sqrt{2\tau/r}\). Taking the maximum over \(w\) commutes with this maximization.

\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
\(A\)&\(B'\)&One realizing incidence support\\
\midrule
\(1-1/r\)&\((132+60r)/71\)&\(1,2,6,7\)\\
\((2+r)/6\)&\((80+88r)/71\)&\(2,3,7,9\)\\
\((5-r)/6\)&\((200-64r)/71\)&\(0,1,3,6,7\)\\
\(1+1/r\)&\((-12+72r)/71\)&\(0,7,9\)\\
\bottomrule
\end{tabular}
\end{center}
These are all coordinatewise undominated pairs. To reproduce the finite calculation, enumerate every subset of two through five rows. For \(k\) rows form signed \((k-1)\)-minors of \(k-1\) independent columns. Discard zero coordinates and test the resulting dependence against all four columns. Divide by its positive mass and evaluate both signs in \(\mathbb Q(\sqrt2)\). This gives 57 minimal supports, and deletion of dominated pairs gives the displayed table. Each listed positive slope is realized by the split slack. The accompanying exact enumeration and the reviewer's separate implementation use the ten incidences of Section~\ref{sec:align}.

\paragraph{Why there is just one change of branch.}
For \(B'>0\) a pair has value \(A\sqrt{2\tau/r}\) up to \(\tau_0=A^2/(2rB'^2)\) and \(B'\tau+A^2/(2rB')\) thereafter. Its value divided by \(\sqrt{\tau}\) is initially constant. On the affine interval the derivative of that ratio is
\[
 \frac{B'\tau-A^2/(2rB')}{2\tau^{3/2}}\ge0 ,
\]
strictly positive past \(\tau_0\). For \(B'=0\) the ratio is constant everywhere. Thus each pair can overtake the maximal pure radial response at most once after release.

For the first pair, put \(X=\sqrt{2r b^2\tau}\). Equality of its affine value with the radial curve is \(X^2-2vX+a^2=0\). The smaller root is below \(a\), outside the affine interval. The larger is \(v+\sqrt{v^2-a^2}=v+2^{3/4}\), giving \eqref{eq:profile}. To check the two intermediate pairs, take \(l=43527/10^5,\ l_+=43528/10^5\). The first pair is affine at both endpoints; its squared value minus \(2v^2\tau/r\) has respective signs \(-,+\). At \(l_+\) the middle pairs are affine and both differences are negative. The last pair is still radial there. These comparisons follow by substituting the four rows and squaring positive quantities in \(\mathbb Q(r)\). The derivative calculation now controls the entire interval below the crossing. Above it, all other affine slopes are strictly less than \(b\) and a remaining radial derivative is at most \(v/\sqrt{2rl}<b\). This proves the stated envelope for all \(\tau>0\).

Above the crossing an attaining triple is \(x=-a/(rb)\), \(y=(\tau-rx^2/2)/\lambda,\ z=0\), using the signed split witness of Section~\ref{sec:align}. Below it both \(x=\pm\sqrt{2\tau/r}\), \(y=z=0\), attain. At the crossing the limiting values agree although the deformations differ. For example the fraction of the mixed family's deficit spent on opening the contact there is \(1-[a/(v+2^{3/4})]^2=0.9925303\ldots\).

\paragraph{The two outer regimes.}
If \(e=o(h^6)\), the transverse term is \(O(h^2C_s)=O(e/h^2)=o(h\sqrt e)\). Equations \eqref{eq:loss} and \eqref{eq:allmap}, with \(N(b_t)=v\) from the table, give the upper coefficient \(v\sqrt{2/r}\). On the four-contact family choose either sign of \(u\) with \(ru^2/2=(1-\varepsilon)e/h^4\); the same equations give the lower coefficient after \(\varepsilon\downarrow0\). If \(h^6=o(e)\), \(e=o(h^4)\), the radial signal is \(O(h\sqrt e)=o(e/h^2)\). The largest linear signal per unit price in the table is \(b\). All other slacks have positive prices and no additional leading signal. The pure split \(u=c_{11}=0,\ c_7=(1-\varepsilon)e/(\lambda h^4)\) realizes the matching lower bound. In both cases the chart shrinks uniformly by Lemma~\ref{lem:loss}. This proves Theorem~\ref{th:joint}.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
Here \(\tau\) denotes the limiting deficit ratio; the predecessors use \(\tau\) for the geometric constant called \(\theta=r-1\) here. The transition at \(\tau_*\) describes a joint limit. Its location at any specified positive \(h\), an effective cutoff, and the law for deficits comparable with \(h^4\) remain open. At a fixed positive distance a trial alignment can give an upper sandwich factor above the limiting prediction. Such a trial leaves open whether the optimal displacement exceeds the prediction. The two exhibited families can tie in leading displacement without having the same finite-distance displacement.

\paragraph{Research standard, status and verification.}
The author's \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version~2.6, editorial edition~2 \cite{aimr}, and its organization and readability companion \cite{guide} govern this work. The theorem is a provisional analytic candidate. The metric argument uses explicit incidences; the global comparison also requires the predecessor premises in Section~1.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the research and retains responsibility. Codex developed the argument and prepared the manuscript and checks. Claude (Anthropic) reviewed the proof note and, in a separate session, the full preceding manuscript revision. ChatGPT (OpenAI) reviewed Version~1 and identified the distinction between the trial sandwich and the optimal distance. Qualified human mathematical examination and formal verification are undocumented. The extent of the author's technical examination is unrecorded.

\paragraph{Tools and supporting material.}
The supporting ZIP contains the sources, runnable checks and the Verification and Reproducibility Report at \path{report/verification.pdf}. The report distinguishes exact identities, finite numerical tests and continuous arguments.

\paragraph{Reuse and corrections.}
Original material is offered under CC0~1.0. Included third-party material retains its own terms. Corrections can be sent via \mbox{\url{https://tally.so/r/XxVr7O}}.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{stability} R.~Barritz, \emph{Sharp shape stability for the symmetric decagon centering gap}, Version~1, 20 November 2026. \href{https://doi.org/10.5281/zenodo.24405997}{doi:10.5281/zenodo.24405997}.
\bibitem{finite}
R.~Barritz, \emph{Exact finite-distance extremizers for the symmetric decagon centering gap},
Version~1, 19 November 2026.
\href{https://doi.org/10.5281/zenodo.24381166}{doi:10.5281/zenodo.24381166}.
\bibitem{quartic}
R.~Barritz, \emph{The sharp quartic centering gap and extremal profiles of
symmetric decagons}, Version~1, 18 November 2026.
\href{https://doi.org/10.5281/zenodo.24354358}{doi:10.5281/zenodo.24354358}.
\bibitem{bl}
K.~Bezdek and A.~E.~Litvak, On the vertex index of convex bodies,
\emph{Adv. Math.} \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Pinpoints refer to \href{https://arxiv.org/pdf/1110.4334v1}{arXiv:1110.4334v1},
19 October 2011.
\bibitem{aimr}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version~2.6, editorial edition~2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R.~Barritz, \emph{Organization and readability of mathematical papers
prepared with AI}, Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\bibitem{ce} R.~Barritz, \emph{Cubic extremizers of the symmetric decagon centering gap}, Version~1, 17 November 2026.
\href{https://doi.org/10.5281/zenodo.24324297}{doi:10.5281/zenodo.24324297}.
\end{thebibliography}
\end{document}